\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,xurl}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={An Improved Subexponential Bound for Deterministic Integer Factorization},
  pdfauthor={Joseph M. Shunia},
  pdfsubject={MSC 2020: 11Y05, 11Y16, 68Q25; integer factorization, exact counting, Boolean tensor networks}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Count}{Count}
\allowdisplaybreaks[2]

\title{An Improved Subexponential Bound for\\
Deterministic Integer Factorization}
\author{Joseph M. Shunia\thanks{Independent researcher, Ann Arbor, Michigan, United States. Email: \texttt{jshunia@gmail.com}.}}
\date{October 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that the complete prime factorization of an $n$-bit integer
can be computed deterministically in time $2^{O(n/\sqrt{\log n})}$
and polynomial space. This establishes the bound conjectured by
Rudich and Rousseau, sharpening their qualitative $N^{o(1)}$ result.
The proof combines OpenAI's quantitative Boolean tensor-contraction
theorem with the linear-size multiplication encoding of Akshima et al.
The encoding permits exact counting of divisors with prescribed binary
prefixes without loss in the exponent. The least prime factor is then
recovered by successive prefix queries, and iteration yields the
complete factorization within the same asymptotic bound.
\end{abstract}

\smallskip
{\small
\par
}

\section{Introduction}

Rudich and Rousseau~\cite{rudich-rousseau} obtained a deterministic
algorithm for integer factorization with running time $N^{o(1)}$.
They further conjectured that the running time can be bounded by
\begin{equation}\label{eq:target}
  \exp\!\left(O\!\left(
  \frac{\log N}{\sqrt{\log\log N}}\right)\right).
\end{equation}
We prove this refinement by combining the quantitative
contraction theorem of OpenAI~\cite{openai-eth} with the
multiplication encoding of Akshima et al.~\cite{ecdl}.

For $N\ge2$, write $n=\lfloor\log_2N\rfloor+1$ for its binary
length. Running times are measured in bit operations, and space
in bits. All logarithms are to base two; their base does not affect
the asymptotic bounds.

\begin{theorem}\label{thm:main}
There is a uniform deterministic algorithm which computes the least
prime factor and the complete prime factorization of every $n$-bit
integer $N\ge2$ in time
\[
  2^{O(n/\sqrt{\log n})}
\]
and space $n^{O(1)}$.
\end{theorem}

Since $n=\Theta(\log N)$, this is the bound in~\eqref{eq:target},
and hence proves Conjecture~1 of~\cite{rudich-rousseau}.
The contribution is the quantitative estimate. The search reduction
is the divisor-prefix procedure of Rudich and Rousseau: count divisors
with a prescribed initial binary word, then recover the least prime
factor one bit at a time. To retain the desired running time, however,
the counting instances must have size linear in $n$.

The multiplication network of Akshima et al. has $O(n)$ edges and
maximum degree $O(n^{3/4})$. Fixing its product word to $N$ and
restricting the leading bits of one factor preserves both bounds.
OpenAI's contraction theorem, which allows degree $O(s^{9/10})$
on a network with $s$ edges, therefore evaluates each count in
$2^{O(n/\sqrt{\log n})}$ time. Polynomially many such counts suffice
for complete factorization. The inequalities between these size and
degree bounds are what allow the conjectured rate to pass through
the reduction unchanged.

We recall the two results in the form needed here, then give the
counting reduction and the factorization algorithm. We also record
the integer-rounded version of the bound used in the formulation
of the conjecture.

\section{Boolean tensor networks}\label{sec:networks}

A \emph{Boolean tensor network} consists of a finite undirected
multigraph $G=(V,E)$ without self-loops and, at each vertex $v$, a
predicate $P_v:\{0,1\}^{\deg(v)}\to\{0,1\}$. The edges incident
to each vertex are ordered. Its contraction is
\[
  \Count(G)=
  \sum_{x\in\{0,1\}^{E}}
  \prod_{v\in V}P_v\bigl(x|_{E(v)}\bigr),
\]
where $x|_{E(v)}$ denotes the ordered tuple of incident edge bits.
Thus the contraction counts the assignments satisfying all vertex
predicates. The predicates are specified by algorithms for evaluating
them, rather than by their full truth tables.

The following form of OpenAI's contraction theorem is recorded
in~\cite[Theorem 2]{ecdl}.

\begin{theorem}[OpenAI {\cite[Theorem D.1]{openai-eth}}]
\label{thm:contraction}
Let $G$ be a Boolean tensor network with $s\ge2$ edges and maximum
degree $O(s^{9/10})$. Suppose that the number of vertices and the
total description length are polynomial in $s$, and that the vertex
predicates are uniformly evaluable in polynomial time. Then
$\Count(G)$ can be computed deterministically in time
\[
  2^{O(s/\sqrt{\log s})}
\]
and polynomial space. The constants are uniform for fixed bounds
on the degree, description length, and predicate evaluation time.
\end{theorem}

For completeness, we explain the specialization from the original
statement; see also~\cite[Remark 1]{ecdl}. That statement requires a
bipartite graph. Subdividing every edge by a vertex carrying the
binary equality predicate produces such a graph, doubles the edge
count, and preserves the contraction. The maximum degree becomes
at most the larger of $2$ and the original degree. The original
statement also computes over a finite coefficient ring. Taking
$\mathbb Z/2^{s+1}\mathbb Z$ recovers the exact integer count, since
\[
  0\le\Count(G)\le2^s<2^{s+1}.
\]
The required precision is linear in the network size, including
after subdivision. These changes therefore preserve the asserted
running time and space.

To encode an arithmetic relation, one designates distinct
\emph{interface edges} for its argument bits. An encoding is
\emph{parsimonious} if each valid assignment to the interface extends
to exactly one satisfying assignment on the remaining edges, and
an invalid assignment has no such extension.

\begin{theorem}[Akshima et al. {\cite[Theorem 3]{ecdl}}]
\label{thm:multiplication}
For every $d\ge1$, the relation $ab=z$, with $0\le a,b<2^d$ and
$0\le z<2^{2d}$, has a parsimonious Boolean tensor-network encoding
with fewer than $1100(d+1)$ edges and maximum degree less than
$136(d+1)^{3/4}$. The network is uniformly constructible in
polynomial time, and its vertex predicates are uniformly evaluable
in polynomial time.
\end{theorem}

The construction in~\cite{ecdl} uses a two-stage Fourier-transform
decomposition to obtain the linear edge bound. Canonical
representations of the intermediate words ensure parsimony.
We shall use both properties: the size bound controls the running
time, while uniqueness of the auxiliary assignments identifies
the contraction with the desired divisor count.

\section{Divisor counts and factorization}\label{sec:factoring}

Represent every integer in $[0,2^n)$ by a word of length $n$,
allowing leading zeros. For a binary word $u$ of length at most $n$,
let
\begin{equation}\label{eq:prefixcount}
  C_N(u)=\#\{d: d\mid N,\ d\ge2,
              \text{the $n$-bit word for $d$ begins with $u$}\}.
\end{equation}
In particular, the empty word is a prefix of every divisor.

\begin{lemma}\label{lem:counts}
The count $C_N(u)$ can be computed deterministically in time
$2^{O(n/\sqrt{\log n})}$ and polynomial space, uniformly in $N$
and $u$.
\end{lemma}

\begin{proof}
Apply Theorem~\ref{thm:multiplication} with $d=n$. Fix the product
word $z$ to the $2n$-bit representation of $N$, and fix the first
$|u|$ bits of $a$ to $u$. Each fixed-bit condition can be conjoined
to the predicate at one endpoint of its interface edge. This leaves
the graph unchanged and preserves uniqueness of the auxiliary
assignments. The modified predicates remain uniformly evaluable
in polynomial time.

The satisfying assignments now correspond bijectively to the
positive divisors $a$ of $N$ whose $n$-bit representations begin
with $u$. Indeed, each such divisor determines its unique cofactor
$b=N/a$, and both are at most $N<2^n$. Parsimony gives exactly
one extension to the remaining edges. Conversely, a satisfying
assignment has $ab=N>0$ and therefore supplies such a divisor.
To obtain $C_N(u)$, subtract $1$ from the contraction if $u$ is a
prefix of the $n$-bit representation of $1$, and subtract $0$
otherwise.

The network has $s=\Theta(n)$ edges: its $4n$ interface edges give
the lower bound, and Theorem~\ref{thm:multiplication} gives the
upper bound. Its maximum degree is $O(n^{3/4})=O(s^{3/4})$,
which satisfies the hypothesis of Theorem~\ref{thm:contraction}.
Its construction and description have polynomial size and cost.
The contraction, and hence the required count, is therefore
computed in time
\[
  2^{O(s/\sqrt{\log s})}=2^{O(n/\sqrt{\log n})}
\]
and polynomial space. The count is at most $N$, so its binary
representation requires only $O(n)$ bits. All bounds are uniform
over the prefixes of length at most $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Start with the empty word $u$. The invariant $C_N(u)>0$ holds
initially because $N$ itself is counted. At each step, compute
$C_N(u0)$, where juxtaposition denotes concatenation. Replace
$u$ by $u0$ if the count is positive, and by $u1$ otherwise.
Continue until $u$ has length $n$.

For $|u|<n$, the divisors counted by $C_N(u)$ partition according
to their next bit, so
\[
  C_N(u)=C_N(u0)+C_N(u1).
\]
The invariant is therefore preserved. Moreover, at every step the
smaller next bit is chosen whenever it admits a completion. The
final word is consequently the lexicographically least word
representing an eligible divisor. Since fixed-length binary words
have the same lexicographic and numerical orders, this is the
smallest divisor of $N$ greater than $1$. It is prime, for otherwise
one of its proper prime divisors would be a smaller eligible divisor
of $N$.

This procedure uses $n$ calls to Lemma~\ref{lem:counts}. Having
found the least prime factor, divide out all its powers and repeat
on the remaining cofactor, stopping at $1$. There are at most $n$
iterations, each on an integer of at most $n$ bits, and hence at
most $n^2$ counting calls. The remaining arithmetic takes polynomial
time. Thus the total running time is
\[
  n^{O(1)}2^{O(n/\sqrt{\log n})}
    =2^{O(n/\sqrt{\log n})}.
\]
The calls are made sequentially and their workspaces reused. The
current cofactor, prefix, count, and accumulated factorization
require only polynomial space. Every step, including construction
of the counting networks, is uniform and deterministic.
\end{proof}

\begin{corollary}\label{cor:conjecture}
Conjecture~1 of Rudich and Rousseau~\cite{rudich-rousseau} holds.
More precisely, there is a positive integer $C$ and a deterministic
machine with finite alphabets which computes the least prime factor
of every $n$-bit integer $N\ge2$ within
\[
  C\,2^{\left\lfloor
    \dfrac{Cn}{\lfloor\sqrt{\lfloor\log_2 n\rfloor}\rfloor+1}
  \right\rfloor}
\]
steps.
\end{corollary}

\begin{proof}
For $n\ge2$, the denominator in the exponent is
$\Theta(\sqrt{\log n})$. Enlarging $C$ absorbs the constants in
Theorem~\ref{thm:main}, the integer rounding, and the finitely many
small input lengths. The algorithm admits a finite-alphabet
machine implementation; a polynomial simulation overhead changes
only the constant in the exponent. If the inputs $0$ and $1$ are
included, their prescribed outputs are handled separately.
\end{proof}

The linear edge bound is essential to this deduction. Substituting
only an $O(n\log n)$ size bound into
Theorem~\ref{thm:contraction} would yield
\[
  2^{O\!\left(n\log n/\sqrt{\log(n\log n)}\right)}
     =2^{O(n\sqrt{\log n})},
\]
which does not give subexponential time in $n$. The multiplication
encoding of Theorem~\ref{thm:multiplication} removes this loss
without exceeding the allowed degree. It is this combination that
establishes the conjectured rate. The estimate concerns asymptotic
complexity; determining useful concrete running times would require
an explicit analysis of the contraction algorithm's constants.

\section*{Acknowledgment}
OpenAI's ChatGPT assisted the author in developing, drafting, and
checking the argument. The author supplied the source manuscripts
and directed the investigation.

\end{document}